\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{indentfirst}
\usepackage{mathtools,amssymb}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks[3]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title[Undecidability of quiver mutation equivalence]{Undecidability of Quiver Mutation Equivalence}
\author{Qiyue Tang}
\date{November 6, 2026}
\begin{document}
\begin{abstract}
We prove that quiver mutation equivalence up to relabeling is undecidable even for a fixed source quiver. We also prove that it is strongly NP-hard.
\end{abstract}
\maketitle

\section{Introduction}

Fomin and Zelevinsky introduced matrix mutation as part of the
definition of cluster algebras \cite[Definition~4.2]{fz}. Mutation of
a seed replaces one cluster variable and updates its exchange matrix.
For a skew-symmetric exchange matrix, this update is an operation
on a quiver, a finite directed multigraph without loops or directed
two-cycles. Iterating it gives the mutation class of the quiver.
Given two quivers, the question is whether their mutation classes
coincide. A matrix is skew-symmetrizable if multiplying its rows
by positive constants makes it skew-symmetric. A quiver is
acyclic if it has no directed cycles.

Early classifications gave ways to describe particular classes.
Fomin and Zelevinsky classified cluster algebras with finitely many
cluster variables by finite Cartan type \cite[Theorem~1.4]{fz2}.
The finiteness of the mutation class of an exchange matrix is a
weaker property. Fomin, Shapiro and Thurston associated exchange
matrices to triangulations of marked surfaces, with flips of arcs
corresponding to mutations \cite{surfaces}. Felikson, Shapiro and
Tumarkin classified the
connected skew-symmetric quivers of finite mutation type on at
least three vertices \cite{fst}, obtaining the surface classes and
eleven exceptional classes. When the class of the source is finite,
enumerating mutations and recording the matrices already visited
terminates and decides membership.

A different method works in small order, where the class need
not be finite. Assem, Blais, Br\"ustle and Samson used descent in
the arrow multiplicities to distinguish the three-vertex quivers
whose classes contain a quiver without directed cycles from those
whose classes do not. In the latter case they classified the
classes, up to permutation and transposition of matrices, by
minimal sorted triples of multiplicities \cite{abbs}.
Seven studied minimal representatives of the diagrams associated
to skew-symmetrizable matrices of order three \cite{seven}.

The general decision problem appears in the 2016 version of
Fomin, Williams and Zelevinsky's \emph{Introduction to Cluster
Algebras} \cite[Problem~2.6.12]{fwz2016}. Fomin, Igusa and Lee
restated it in their work on universal quivers
\cite[Remark~2.3]{fil}. Their construction puts every quiver of a
given order into a representative of one mutation class as a full
subquiver, obtained by retaining a subset of the vertices and all
arrows between them. Fomin asked for a decision algorithm for
two specified quivers in his OPAC 2022 lecture
\cite[slide~7]{opac}. The later version of the book records the
quiver problem and its matrix extension
\cite[Problems~2.6.14 and~2.8.2]{fwz}.

Soukup obtained complexity lower bounds for a related question
from the same lecture, in which the target is specified by a
property of its arrows. An ice quiver has a specified subset
of frozen vertices, at which mutation is disallowed. Soukup
proved that deciding whether an ice quiver can be mutated so
that there are no arrows between its frozen vertices is strongly
NP-hard \cite{soukup}.
Fomin and Neville constructed arbitrarily long mutation cycles
at every fixed order at least four. They showed that steepest
descent cannot in general produce shortest mutation paths
\cite{fn}. More recently, Armstrong-Williams, Hirst, Jackson and
Lee gave a finite search for deciding whether a four-vertex
quiver has an acyclic representative in its class. They also
decide equivalence of two four-vertex quivers when at least one
has such a representative \cite[Corollaries~5.2 and~5.7]{awhjl}.

We formulate the problem in matrix coordinates. For vertices
\(i,j\) of a labeled quiver, let \(b_{ij}\) be the number of arrows
\(i\to j\) minus the number of arrows \(j\to i\). This gives an
integer skew-symmetric matrix \(B=(b_{ij})\), and every such
matrix specifies a quiver by this convention. Write
\([x]_+=\max(x,0)\) for real \(x\). Mutation of \(B\) at vertex
\(k\) is the matrix \(\mu_k B\) with entries
\begin{equation}\label{eq:mutation}
(\mu_k B)_{ij}=
\begin{cases}
-b_{ij},&i=k\ \text{or}\ j=k,\\
b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,&i,j\ne k.
\end{cases}
\end{equation}
Two matrices \(B,C\) of order \(n\) are mutation equivalent if
\[
C=P^{T}\mu_{k_t}\cdots\mu_{k_1}(B)P
\]
for a permutation matrix \(P\) of order \(n\), an integer \(t\geq 0\),
and indices \(k_1,\ldots,k_t\) in \(\{1,\ldots,n\}\), applied in that
order. The empty word acts as the identity. Mutation is involutive and equivariant under relabeling by \eqref{eq:mutation}. Thus allowing relabelings between mutations gives the same equivalence. In constructions that temporarily designate vertices as frozen, we still use \eqref{eq:mutation} on the entire square matrix and allow mutations only at the other vertices. In particular entries between frozen vertices are retained.

A language is computably enumerable, or recursively enumerable, if an algorithm halts and accepts exactly its members. It is computably enumerable complete if, in addition, every computably enumerable language reduces to it by a total computable map preserving membership. Here strong NP-hardness means NP-hardness under polynomial-time many-one reductions even when integer magnitudes are written in unary. The reduction below establishes it with a fixed polynomial bound in the matrix order.

\begin{theorem}
\label{thm:undecidable}
Mutation equivalence of two integer skew-symmetric matrices is
recursively enumerable complete under computable many-one
reductions, with all indices mutable and with a simultaneous final
row and column permutation allowed. There is a fixed all-even
skew-symmetric matrix whose equivalence to an input all-even
skew-symmetric matrix of the same order is already recursively
enumerable complete.
\end{theorem}

\begin{theorem}\label{thm:strong-np}
Mutation equivalence up to simultaneous permutation is NP-hard on
pairs of even skew-symmetric integer matrices of order \(N\) whose entries
have magnitude \(O(N^3)\). The reduction is polynomial also when the
matrix entries are given in unary.
\end{theorem}

Theorem~\ref{thm:undecidable} answers Fomin's question: the general
two-quiver problem is undecidable and hence lies outside NP.
Computable completeness extends to skew-symmetrizable matrices.
Indeed, one can check skew-symmetrizability by testing for a zero
diagonal and opposite signs at every nonzero pair \(b_{ij},b_{ji}\).
A pair with exactly one zero entry is rejected. On each connected
component of the graph with edges \(\{i,j\}\) for \(b_{ij}\ne0\),
set one diagonal scale to one and propagate the ratios
\(-b_{ij}/b_{ji}\) from the scale at \(i\) to the scale at \(j\);
check that all prescribed ratios agree. On valid inputs, enumerate
mutation words and endpoint permutations. The skew-symmetric
subclass supplies the hardness.

The proof of Theorem~\ref{thm:undecidable} first realizes a fixed
group word problem as simultaneous reachability of four rows under
reflections. A kernel vector and auxiliary rows force a successful
mutation word to implement those reflections. For
Theorem~\ref{thm:strong-np}, the controls select candidate triples,
and the change in the data rows detects whether each element is
covered exactly once.

\section{A fixed reflection group with undecidable membership}
\label{sec:reflection}

Fix an effective enumeration of Turing machines and let
\(\mathcal K\) contain the positive integers \(n\) for which machine
\(n-1\) halts on empty input. This set is computably enumerable
complete with integers encoded in binary: on a proposed input to
any semidecision procedure, encode the machine that runs that
procedure on the input and halts exactly on acceptance.
Consider the group
\[
 H=\langle a,b\mid [b,a^n b a^{-n}]=1\quad(n\in\mathcal K)\rangle,
 \qquad [g,h]=ghg^{-1}h^{-1}.
\]
To identify these relations, let \(R\) have generators \(b_i\), \(i\in\mathbb
Z\), with defining relations \([b_i,b_j]=1\) whenever
\(|i-j|\in\mathcal K\). The shift \(b_i\mapsto b_{i+1}\) defines an
automorphism, and its semidirect product with the infinite cyclic group
generated by \(a\) has the displayed presentation for \(H\). Indeed,
eliminating \(b_i=a^ib_0a^{-i}\) reduces the defining relations to those
displayed, with \(b=b_0\). If \(n\notin\mathcal K\), mapping every \(b_i\)
other than \(b_0,b_n\) to the identity gives a retraction onto the free
group on \(b_0,b_n\): every defining commutation relation has at most
one retained generator. The commutator of the two free generators
is a nonempty reduced word. Therefore
\[
 n\in\mathcal K \quad\Longleftrightarrow\quad
 [b,a^n b a^{-n}]=1 \text{ in }H.
\]
By Higman's embedding theorem \cite{higman}, the finitely generated
recursively presented group \(H\) embeds in a finitely presented group
\(G\). Fix such an embedding. The images of \(a,b\) are fixed finite
words in the generators of \(G\), so substitution gives a computable
reduction to the word problem of \(G\). That word problem is recursively
enumerable by enumerating products of conjugates of the finitely many
relators and their inverses.

For each generator \(a_i\) of \(G\), adjoin a generator \(t_i\) with
\(t_i^2=1\) and \(t_i a_i t_i=a_i^{-1}\). Each step is a free product
with amalgamation along \(\langle a_i\rangle\): the second factor is
\(\langle a_i\rangle\rtimes C_2\), with \(C_2\) cyclic of order two, for the inversion action on the cyclic
group \(\langle a_i\rangle\). The normal form for a free product with
amalgamation \cite[Chapter~I, Section~1]{serre} gives an embedding at each step. The resulting finitely
presented group \(G_0\) is generated by involutions \(t_i,t_i a_i\), since
\(a_i=t_i(t_i a_i)\). It has a recursively enumerable complete word
problem. We may take its free product with additional copies of \(C_2\)
so that it has at least two generators in the chosen involution
presentation. Write this fixed presentation as
\(G_0=\langle\mathcal A\mid R_1,\ldots,R_r\rangle\), where
\(q^2\) is among the defining relators for each \(q\in\mathcal A\).

Let \(F\) be the free group on \(\mathcal A\cup\{x\}\), where \(x\) is a
new generator. Let \(\theta\) be the automorphism of \(F\) sending each
basis generator to its inverse. Define
\[
 \mathcal T=\mathcal A\cup\{x\}\cup
 \{R_j,qR_j: q\in\mathcal A\cup\{x\},\ 1\le j\le r\},
 \qquad E=F/\langle\!\langle \theta(g)g:g\in\mathcal T\rangle\!\rangle.
\]
Here double angle brackets denote normal closure. Write
\(\pi:F\to E\) for the quotient map. The normal closure is
\(\theta\)-invariant since \(\theta(\theta(g)g)=g\theta(g)\) is conjugate
to \(\theta(g)g\). Denote the induced automorphism of \(E\) by \(\bar\theta\). The relator from \(R_j\) gives
\(\theta(R_j)=R_j^{-1}\) in \(E\), and that from \(qR_j\) gives
\(q^{-1}R_j^{-1}qR_j=1\). Thus the images of all \(R_j\) are central.
Moreover the natural map \(F\to G_0*\langle x\rangle\) factors through
\(E\), since \(\theta(R_j)\) and \(R_j\) have the same image in \(G_0\)
and \(q^{-1}q=1\). For a word \(u\) on \(\mathcal A\), if \(u=1\) in
\(G_0\) its image in \(E\) is a product of central relators and their
inverses. If \(u\ne1\) in \(G_0\), then \([x,u]\ne1\) in the free
product by its reduced normal form. We obtain
\begin{equation}
 u=1\text{ in }G_0\quad\Longleftrightarrow\quad [x,u]=1\text{ in }E .
 \label{eq:commutator}
\end{equation}

In \(F\times F\), let \(M\) be generated by \((g,g^{-1})\) for
\(g\in\mathcal T\). The basis generators supply all
\((a,\theta(a))\), \(a\in F\), forming the twisted diagonal. For each \(g\in\mathcal T\),
\[
 (g,\theta(g))^{-1}(g,g^{-1})=(1,(g\theta(g))^{-1}).
\]
Since \(g\theta(g)=g(\theta(g)g)g^{-1}\), conjugation by the twisted
diagonal generates \(\{1\}\times\ker\pi\) from these products.
Every generator of \(M\) satisfies the condition on the right
below, and multiplying \((a,b)\) satisfying the condition by
\((a,\theta(a))^{-1}\) gives an element of \(\{1\}\times\ker\pi\).
\begin{equation}
 M=\{(a,b)\in F\times F:\pi(b)=\bar\theta(\pi(a))\}.
 \label{eq:fibre}
\end{equation}
The factor swap normalizes \(M\) since it sends each specified
generator to its inverse.

We realize \(F\) inside the level-four congruence subgroup of
\(\operatorname{SL}_2(\mathbb Z)\), consisting of the matrices
congruent to the identity modulo \(4\). The matrices
\[
 U=\begin{pmatrix}1&4\\0&1\end{pmatrix},
 \qquad V=\begin{pmatrix}1&0\\4&1\end{pmatrix}
\]
generate a free group. In their fractional linear action on the
real projective line, \(U^n z=z+4n\) and \(V^n z=z/(4nz+1)\).
For \(n\ne0\), \(U^n\) sends \(|z|<1\) into \(|z|>1\). On the
latter set, \(|V^n z|\le (4|n|-1/|z|)^{-1}<1\), with
\(V^n(\infty)=1/(4n)\).
To see
faithfulness, a reduced alternating word can be conjugated, if
necessary, to one beginning and ending with a power of the same
letter: for a word beginning in \(U\) and ending in \(V\), conjugate by
a power of \(U\) that does not cancel the first syllable, and likewise
with the letters exchanged. Such a word maps one of the two disjoint
sets into the other. The projective action is therefore faithful as
well. Assign distinct \(U^iVU^{-i}\), for positive integers \(i\), to
the basis generators of \(F\). A reduced word in these conjugates,
after combining consecutive powers of the same conjugate, expands
to nonzero \(V\)-powers separated by nonzero \(U\)-powers. This
defines a faithful embedding and its image does not contain \(-I\).

Use the coordinate order \((a,b,c,d)\) on the entries of a \(2\times2\)
matrix and write
\[
 J=\begin{pmatrix}0&0&0&1\\0&0&-1&0\\0&-1&0&0\\1&0&0&0\end{pmatrix}.
\]
The bilinear form with matrix \(J\) has quadratic form \(2\det X\).
Represent \((g,h)\in F\times F\) by \(X\mapsto gXh^{-1}\) and the
factor swap by \(s(X)=-\operatorname{adj}(X)\). For \(2\times2\) matrices,
\(\operatorname{adj}(X)=\operatorname{tr}(X)I-X\), where the trace
is the sum of the diagonal entries. The adjugate reverses
multiplication, and \(\operatorname{adj}(g)=g^{-1}\) for \(g\in F\).
Thus \(s(g\,s(X)h^{-1})=hXg^{-1}\). If an
element \((g,h)\) acts trivially, taking \(X=I\) gives \(g=h\), which
then commutes with every \(X\) and is scalar. The only possibility is
\(g=h=I\) since \(-I\) is absent. The factor \(F\times F\) acts by
determinant-one maps on the four-dimensional matrix space, whereas
\(s\) fixes the traceless subspace and negates \(I\), so has determinant \(-1\). Thus the semidirect product
representation is faithful.

For \(g\in F\), let \(v_g\) be the column vector of its matrix entries.
The \(2\times2\) adjugate identity
\(\operatorname{adj}(Y)=\operatorname{tr}(Y)I-Y\) gives
\[
 r_g(X):=-g\operatorname{adj}(X)g
   = X-\operatorname{tr}(g^{-1}X)g,
 \qquad r_g=I-v_g(v_g^{\mathsf T}J),\quad v_g^{\mathsf T}Jv_g=2.
\]
Indeed, \(g\operatorname{adj}(g^{-1}X)=g\operatorname{adj}(X)g\),
and the trace pairing \(\operatorname{tr}(g^{-1}X)\) equals
\(v_g^{\mathsf T}J\) applied to the entry column of \(X\).
Taking \(X=g\) gives \(v_g^{\mathsf T}Jv_g=2\). The
group \(K_0\) generated by \(r_1\) and the \(r_g\) for \(g\in\mathcal T\)
is the image of \(M\rtimes\langle s\rangle\), since \(r_1=s\) and
\(r_gs\) represents \((g,g^{-1})\). For \(w=[x,u]\), write \(L_w\) for
the matrix of left multiplication by \(w\). Faithfulness,
\eqref{eq:fibre} and \eqref{eq:commutator} give
\begin{equation}
 L_w\in K_0 \quad\Longleftrightarrow\quad (w,1)\in M
 \quad\Longleftrightarrow\quad u=1\text{ in }G_0 .
 \label{eq:membership}
\end{equation}

\section{A simultaneous orbit of four rows}
\label{sec:frame}

List the matrices \(1\) and \(g\in\mathcal T\) as \(g_1,\ldots,g_m\),
allowing repetitions. Write \(v_i=v_{g_i}\), and let \(T_0\) have these
columns. They span \(\mathbb Q^4\): the list includes \(I\) and at
least three conjugates
\[
 U^i V U^{-i}=\begin{pmatrix}1+16i&-64i^2\\4&1-16i\end{pmatrix}
\]
for distinct positive \(i\). Subtracting \(I\) gives three traceless
matrices whose coordinates are independent by the Vandermonde
determinant on \(1,i,i^2\).
Set \(A=T_0^{\mathsf T}JT_0\). Since \(T_0\) is surjective and \(J\)
invertible, \(\ker A=\ker T_0\), so \(A\) has rank four. Its entries
are \(A_{ij}=\operatorname{tr}(g_i^{-1}g_j)\).
Every \(A_{ij}\) is congruent to \(2\)
modulo \(16\), since the determinant condition for a matrix \(I+4Z\)
gives \(\operatorname{tr}(I+4Z)=2-16\det Z\).

Choose an odd integer \(L>2+\max_{i\ne j}|A_{ij}|/2\). Index a
symmetric matrix \(D\) by \(i+,i-\) for \(1\le i\le m\). Set the
diagonal to \(2\), set \(D_{i+,i-}=D_{i-,i+}=0\), and for \(i\ne j\)
put
\[
 D_{i+,j+}=D_{i-,j-}=-L+A_{ij}/2,\qquad
 D_{i+,j-}=D_{i-,j+}=-L-A_{ij}/2 .
\]
The off-diagonal entries joining distinct blocks \(\{i+,i-\}\) are
negative even integers of magnitude at least \(2\). Let \(W\) be the
free product of \(m\) copies of \(C_2\times C_2\), with generators
\(s_{i+},s_{i-}\) in factor \(i\). It acts on column vectors by
\(R_k=I-e_kD_{k,*}\), where \(e_k\) is the coordinate column and
\(D_{k,*}\) is row \(k\). Since \(D_{kk}=2\),
\(R_k^2=I\) and \(R_k^{\mathsf T}DR_k=D\) by expansion.
For mates \(k,j\), \(D_{kj}=D_{jk}=0\), so the cross terms in
\(R_kR_j\) and \(R_jR_k\) vanish and the matrices commute.
For \(h\in W\), write \(R_h\) for the resulting column action. The action by right multiplication on rows
has the coordinate formula
\begin{equation}
 x'_k=-x_k,\qquad x'_j=x_j-D_{kj}x_k\quad(j\ne k).
 \label{eq:row-reflection}
\end{equation}

Let \(\iota\) swap \(i+\) with \(i-\) for every \(i\), both on vectors
and on the generators of \(W\). The formula for \(R_k\) gives
\(\iota R_k\iota^{-1}=R_{\iota(k)}\). In the eigenspaces
\((z,z)\) and \((z,-z)\), \(z\in\mathbb Q^m\), with the two groups
of coordinates ordered by sign, the operator \(D\) acts by
\[
 (2+2L)I-2L\mathbf 1\mathbf 1^{\mathsf T},\qquad A,
\]
where \(\mathbf 1\) is the all-ones column of length \(m\).
The Gram matrices in these coordinates are twice the displayed
operator matrices. The first operator
block is nonsingular, with eigenvalues \(2+2L\) and \(2-2L(m-1)\).
Thus the radical of the form with matrix \(D\) is the copy of
\(\ker A\) in the antisymmetric part. The quotient decomposes into
orthogonal nondegenerate symmetric and antisymmetric subspaces of
dimensions \(m\) and four, respectively.

The quotient action is faithful. To prove this on the dual row
space, begin with the row \(-\mathbf 1_{2m}^{\mathsf T}D\), all of
whose entries are \(2L(m-1)-2>0\), where \(\mathbf 1_{2m}\) denotes
the all-ones column of length \(2m\). Each syllable of a reduced free
product word fires a nonempty subset of one block by
\eqref{eq:row-reflection}. After the first syllable its selected
coordinates are negative, the unselected coordinate, if present,
is positive, and every coordinate outside the block is at least the
sum \(R>0\) of the absolute values of the negative coordinates:
each outside coordinate has gained at least \(2R\).
Suppose the next syllable uses a different block, with fired
coordinates totaling \(T\ge R\). Each old negative entry becomes at
least \(-R+2T\ge T\), and each other coordinate outside the new block
gains at least \(2T\) from a positive starting value. The selected entries become negative with
total absolute value \(T\), and any unselected mate remains
positive. This inductive invariant shows that the final row differs
from the initial row. The isomorphism \(x+\ker D\mapsto x^{\mathsf T}D\)
from the column quotient to the row space commutes with \(\iota\).
Since \(R_h^{\mathsf T}DR_h=D\), right multiplication of this row by
\(R_h\) gives \((R_h^{-1}x)^{\mathsf T}D\). This proves faithfulness
on the column quotient as well.

Write \(S\) for the four-dimensional antisymmetric subspace of the
quotient. An element preserving \(S\) also preserves \(S^\perp\),
so it commutes with \(\iota\) on the quotient. Faithfulness implies
that it is fixed by the automorphism \(\iota\) of \(W\). Uniqueness of
reduced words in the free product shows that each syllable must be
fixed by the swap within its block. Thus the stabilizer of \(S\) is
generated by \(c_i=s_{i+}s_{i-}\), \(1\le i\le m\). On an
antisymmetric vector \((z,-z)\), \(c_i\) replaces \(z\) by
\(z-e_i(Az)_i\). The map \(z\mapsto T_0z\) identifies \(S\) with
\(\mathbb Q^4\) since \(\ker A=\ker T_0\). In this identification \(c_i\)
acts as the reflection with normal \(v_i\).

For \(z\in\mathbb Q^4\) define the row \(f(z)\) by
\[
 f(z)_{i+}=z^{\mathsf T}Jv_i,\qquad f(z)_{i-}=-z^{\mathsf T}Jv_i .
\]
For \(z=T_0y\) the row \(f(z)\) equals \((y,-y)^{\mathsf T}D\),
where \((y,-y)\) denotes a column. Since \(T_0\) is surjective
and \(J\) invertible, \(f\) is injective with image the antisymmetric
part of the row space of \(D\). Integral columns give integral rows. Formula~\eqref{eq:row-reflection} gives
\(f(z)c_i=f(r_{g_i}z)\). For a product \(h\) of the \(c_i\) this becomes
\(f(z)h=f(\rho(h)^{-1}z)\), where \(\rho(h)\) denotes the action
on \(S\) in the identification with \(\mathbb Q^4\). This follows by applying the generators in
row order and using that each reflection is an involution.

For \(w=[x,u]\), the four rows \(f(e_a)\), \(1\le a\le4\), and the
four rows \(f(L_w e_a)\), where \(e_a\) are the coordinate columns of
\(\mathbb Q^4\), each span the same antisymmetric subspace. A word
sending the former frame to the latter must preserve that subspace.
By the column-to-row isomorphism, its stabilizer is again generated
by the \(c_i\). Equality of the four rows is equivalent to
\(\rho(h)^{-1}=L_w\). Conversely an expression for \(L_w\) in the
generating reflections supplies the reversed expression in the
\(c_i\) for the row action. Consequently
\begin{equation}
 (f(e_a))_{a=1}^4\text{ and }(f(L_w e_a))_{a=1}^4
 \text{ are in the same }W\text{-orbit}
 \quad\Longleftrightarrow\quad u=1\text{ in }G_0 .
 \label{eq:frame}
\end{equation}
\section{Radical transport and mutation words}
\label{sec:transport}

We use some intermediate skew-symmetric matrices with specified
frozen indices, at which mutation is forbidden. An index outside this
set is called active. The principal block is the submatrix on active
indices. Mutations are computed on the full square matrix, including
the block between frozen indices. A row from a frozen index,
restricted to the principal columns, is called a frozen row.

For a skew-symmetric principal block \(B=(b_{ij})\) and a column \(v\)
in its kernel, set
\[
 S_k=\sum_j[b_{kj}]_+v_j=\sum_j[-b_{kj}]_+v_j .
\]
The equality follows from \(Bv=0\), with \(j\) ranging over the active
indices. Transport \(v\) across mutation at \(k\) by replacing \(v_k\)
with \(S_k-v_k\). To check the kernel equation, write
\(E_k=I\) except that its \(k\)-th column has entry \(-1\) at \(k\)
and entry \([b_{ik}]_+\) at \(i\ne k\). Write \(B'=\mu_k B\). In \(E_k B E_k^{\mathsf T}\) the incident
entries are negated. Off the \(k\)-th row and column the correction is
\[
 [b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+
 =[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+ .
\]
Thus \(B'=E_k B E_k^{\mathsf T}\), and \(E_k^2=I\) since the
\(k\)-th diagonal entry is \(-1\).
Thus the transported column is \(E_k^{\mathsf T}v\), since
\(\sum_i[b_{ik}]_+v_i=\sum_i[-b_{ki}]_+v_i=S_k\).
The transport is involutive because the positive and negative
budgets at \(k\) exchange under mutation. For a frozen row \(q\),
with updated row \(q'\), the two sums in \(S_k\) give
\[
 \sum_{j\ne k}(q'_j-q_j)v_j
 =[q_k]_+S_k-[-q_k]_+S_k=q_k S_k .
\]
The new \(k\)-term is \(-q_k(S_k-v_k)\), so
\begin{equation}
 q'v'=qv.
 \label{eq:charge}
\end{equation}
In particular the equation holds for a frozen row incident to only
one connected component, using its restriction to that component.

If two indices have zero exchange entry, either mutation preserves
the entire row and column of the other index. The two mutations
therefore commute: the two corrections to any entry outside the
selected rows and columns depend on unchanged data and add in either
order. The transported coordinate updates also commute, since each
budget is independent of the other's coordinate.

\begin{lemma}
\label{lem:normalization}
Suppose every entry of the principal block is even, \(v\ge0\), and
\(S_k\ge2v_k\) initially at every active index. Every word has a
representative with the same full matrix and transported endpoint
column, along which all coordinates of \(v\) are nondecreasing.
The representative is obtained by zero-entry commutations and
cancellations of consecutive equal letters. If \(v>0\) initially and
all the initial budget inequalities are strict, every step of the
representative is a strict increase.
\end{lemma}

\begin{proof}
Evenness is preserved by the mutation formula. At a nonnegative
column, suppose mutation at \(k\) strictly decreases
its coordinate and mutation at \(j\ne k\) would not increase its
coordinate. Then \(S_k<2v_k\), so \(v_k>0\). If \(v_j=0\), then \(S_j=0\), so \(j\) is not joined to
\(k\), whose coordinate is positive. If \(v_j>0\), a nonzero edge of
magnitude \(c\ge2\) would give \(S_k\ge cv_j\) and \(S_j\ge cv_k\),
using the sum with the corresponding edge sign in each row.
Their product would contradict \(S_k<2v_k\), \(S_j\le2v_j\).
Thus \(b_{kj}=0\).

In a word with a strict decrease, take the first such step \(k\).
The inverse of the preceding step is a nonincrease. If its letter
differs from \(k\), the preceding argument permits commuting \(k\)
back one step, with its budget and coordinate unchanged. Continue
left until the letter cancels against a preceding \(k\). If no such
letter were met, there would be a strict decrease at the initial
column. All states tested before the decreasing step belong to the
original nondecreasing prefix. Repeating the shortening operation
terminates with the asserted representative.

Under the strict initial hypothesis no equality \(S_k=2v_k\) can
arise on a nondecreasing path. Inductively, the selected step is
strict, so its inverse is a strict decrease. Each neighbor must
then be strictly increasing by the first part of the proof.
At every nonneighbor, the row, budget and coordinate are unchanged.
The selected direction itself strictly decreases in reverse. Thus
there are no flat directions after the step, completing the
induction.
\end{proof}

\section{Realizing the row orbit by mutations}
\label{sec:core}

Use the index set of \(D\) from Section~\ref{sec:frame}, and choose a
skew-symmetric matrix \(E=(E_{st})\) on that index set with
\(|E_{st}|=-D_{st}\) for \(s\ne t\). Replace each \(s\) by two
active vertices \(s0,s1\), and define the \(4m\times4m\) principal
block by
\[
 B_{s\epsilon,t\eta}=(-1)^{\epsilon+\eta}E_{st}
 \qquad(\epsilon,\eta\in\{0,1\}).
\]
The two vertices replacing \(s\) have opposite columns and no edge
between them. Vertices over distinct blocks \(\{i+,i-\}\)
of \(D\) are adjacent, so the principal graph is connected.
The all-ones column lies in the kernel because each pair has
opposite columns. Each budget at \(s0\) or \(s1\) counts one
incidence of magnitude \(-D_{st}\) for every \(t\ne s\).
The two indices in any other block contribute \(2L\) in total.
Thus each budget is \(2L(m-1)>2\).

For each \(s\), add one frozen row \(4(e_{s0}-e_{s1})^{\mathsf T}\),
where \(e_{s\epsilon}\) denotes the active coordinate column at
\(s\epsilon\). Call these the marker rows. Add four frozen rows
obtained by duplicating each entry of \(4f(e_a)\), \(1\le a\le4\),
on the corresponding pair. The target has the same principal
block and marker rows and replaces \(4f(e_a)\) by \(4f(L_we_a)\)
in the four duplicated rows. In this section compare the principal
block and frozen rows and allow an arbitrary permutation of the
active vertices, with every frozen index fixed.

\begin{proposition}
\label{prop:core}
The specified target is reachable if and only if the two frames
in \eqref{eq:frame} are in the same \(W\)-orbit.
\end{proposition}

\begin{proof}
Suppose a mutation word reaches the target up to permutation.
Pull back the target data, including the marker supports, by
the endpoint permutation. Normalize the word by
Lemma~\ref{lem:normalization}, transporting the all-ones column.
Every remaining step strictly increases its coordinate. At the
endpoint, \eqref{eq:charge} forces the two transported coordinates
in each pair to agree, since the corresponding marker has initial
charge zero. The pair's two budgets also agree by the opposite
principal rows.

For a nonempty word, let \(k\) be the first letter in reverse
order and \(j\) its
mate in the endpoint pair. Undoing \(k\) is a strict decrease,
and the equal coordinates and budgets make mutation at \(j\) a
strict decrease as well. They are nonadjacent. After undoing \(k\),
the decrease at \(j\) persists. Every subsequent reversed letter
before \(j\) is a strict decrease and hence has zero edge to \(j\)
by the critical-pair argument in Lemma~\ref{lem:normalization}.
Its mutation leaves the budget and coordinate at \(j\) unchanged.
The letter \(j\) must occur, since otherwise \(j\) would still be a
strict decrease at the initial state. Commuting it left next to
\(k\) preserves strict decrease at each crossed step because each
interchange is across a zero entry.

Mutating both members of a pair with opposite principal columns
swaps the two principal labels. For two entries \(x,y\) on a
two-step path, its correction is
\([x]_+[y]_+-[-x]_+[-y]_+\). Replacing \((x,y)\) by
\((-x,-y)\) negates this correction. In the principal block
the two paths through the selected pair have these opposite
entries, so their corrections cancel, and the incidences with
the pair reverse. The selected marker also sees opposite entries
on the two paths and hence changes only by negation on its support. All other
marker rows remain fixed. The transported coordinates on the
selected pair change by the same amount. For a row constant on
each pair, with value \(d_s\) on pair \(s\), the two mutations
give
\[
 d'_s=-d_s,\qquad d'_t=d_t-D_{st}d_s \quad(t\ne s).
\]
Indeed the incidences from the two selected columns to a fixed
outside column are opposite and their magnitudes are
\(-D_{st}\), so their corrections sum to
\(([d_s]_+-[-d_s]_+)|D_{st}|=-D_{st}d_s\). The resulting row is again constant on
each pair. These calculations apply equally in the reverse word.

Remove the two reversed mutations and repeat until the word is
empty, at which point the pulled-back principal and mixed data
are those of the source. The endpoint of the
remaining prefix has the same pair structure and the same named
marker supports, with possible changes of signs. The degrees in
each pair agree, and the remaining reverse steps are strict
decreases. Thus the whole word decomposes into complete pair moves.
Since every named support is preserved down to the source, the
endpoint permutation preserves each individual pair and acts
trivially on the four duplicated rows. The displayed action on their
common pair values is exactly \eqref{eq:row-reflection}.

Conversely every simple row reflection is realized by its complete
pair move, followed by swapping the two active labels to restore
the principal matrix and the sign of its marker. Such swaps can
be moved to the end, conjugating the intervening mutations by
relabeling their indices. A word carrying one frame to the other
therefore realizes the required endpoint.
\end{proof}

\section{Restoring the entries between frozen indices}

For each unordered pair of frozen indices \(f,g\), add a separate
four-vertex active component. Choose an order \(f,g\) for the pair.
Its principal block and its only nonzero frozen rows are
\[
 P=\begin{pmatrix}
 0&2&0&-2\\-2&0&2&0\\0&-2&0&2\\2&0&-2&0
 \end{pmatrix},\qquad q_f=(2,-2,2,-2),\qquad q_g=(0,2,-2,0).
\]
Number the vertices \(0,1,2,3\) and mutate \(0,2,1,3\). The
following table gives the six upper-triangular entries of the
principal block in the order \(01,02,03,12,13,23\), the two frozen
rows, and the cumulative change of \(b_{fg}\). All entries follow
from the mutation formula.
\[
\begin{array}{c|r|r|r|r}
 \text{last mutation}&\text{principal entries}&q_f&q_g&
 \Delta b_{fg}\\\hline
 0&(-2,0,2,2,-4,2)&(-2,2,2,-2)&(0,2,-2,0)&0\\
 2&(-2,0,2,-2,0,-2)&(-2,2,-2,2)&(0,-2,2,0)&4\\
 1&(2,-4,2,2,0,-2)&(2,-2,-2,2)&(0,2,-2,0)&8\\
 3&(2,0,-2,2,0,2)&(2,-2,2,-2)&(0,2,-2,0)&8
\end{array}
\]
Thus the word restores all data except the designated entry, which
increases by \(8\), and its skew-symmetric counterpart. The inverse
word decreases that entry by \(8\). The initial value of \(b_{fg}\)
does not enter any correction at the four active vertices, so
both identities hold at every initial value of that entry.

Use the same four-vertex data at both endpoints and set the
frozen--frozen block to zero at both. In the main component all
frozen incidences start as multiples of four and remain so. Every
change of a frozen--frozen entry during a main-component word is
therefore divisible by \(16\). The four-vertex words and their
inverses can cancel all those changes independently.

Conversely, no active mutation can join distinct active
components, and involutivity then prevents a component from
splitting. The main component is the unique component with more
than four vertices. Any successful endpoint permutation therefore
preserves its vertex set. Mutations in other active components do
not affect its principal or mixed data. Restricting a successful
word to the main component now gives the endpoint of
Proposition~\ref{prop:core}. This realizes \eqref{eq:frame} by an
equivalence of full square matrices with specified frozen indices.

\section{Making every index mutable}
\label{sec:unfreeze}

We use the following construction on two all-even
skew-symmetric endpoints with specified frozen indices. At each
frozen index \(f\) attach two oriented three-cycles of weight
\(G_f\), where \(G_f\) is an even integer at least two. Join only one
vertex of each triangle to \(f\) by a single edge of magnitude
\(G_f\), with opposite signs for the two entries in row \(f\).
The triangles are otherwise disjoint from the old matrix and from
one another. Their data are the same at both endpoints.

\begin{proposition}
\label{prop:freeze}
Suppose every successful ordinary endpoint permutation of the
enlarged matrices preserves the sets of old active and old frozen
indices. Then any ordinary equivalence gives an equivalence on
the old matrices by mutating only old active indices, with the
induced permutation on the old sets. Conversely such an equivalence
lifts whenever its endpoint permutation extends to the attached
triangles preserving their attachment data.
\end{proposition}

\begin{proof}
Give every old index coordinate zero and every new index
coordinate one. This column lies in the initial kernel. Each
oriented triangle has row sums zero, and its contribution at its
attachment index cancels that of the opposite triangle. The
budgets are \(G_f\) on both triangles and at \(f\), and zero on
old active indices. Lemma~\ref{lem:normalization} applies with all
indices allowed.

At the enlarged target, sum the three equations of the kernel
column over the vertices of either triangle at \(f\). The
internal terms cancel by the zero column sums. Indeed, for the
triangle vertex set \(T\) and its attachment vertex \(h\),
\[
 0=\sum_{i\in T}(Bv)_i
   =\sum_{j\in T}\Bigl(\sum_{i\in T}b_{ij}\Bigr)v_j+b_{hf}v_f
   =\pm G_fv_f .
\] The same holds at a permuted target by pulling
back the target triangles by the permutation, so all old frozen
coordinates are zero there. Along a normalized successful word
they stay zero by monotonicity.

Suppose the word has a first mutation at an old frozen index
\(f\). Before this step no mutation joins a triangle to the rest
of the matrix except at its attachment index. A mutation inside
a triangle cannot introduce an edge between two different old
indices, since the triangle has just one old neighbor. Each
triangle column is in the kernel of its own current principal
block because the attachment coordinate is zero. Its attachment
row from \(f\) has conserved charge by \eqref{eq:charge}, so the
two charges remain \(G_f\) and \(-G_f\). On the triangle \(T\)
with charge \(G_f\), nonnegativity gives
\(\sum_{j\in T}[b_{fj}]_+v_j\ge\sum_{j\in T}b_{fj}v_j=G_f\).
Thus the positive incidence budget at \(f\) is at least \(G_f\). Mutation at \(f\) would increase its
coordinate from zero, which is impossible. Deleting the triangle
letters now gives the asserted old word. Conversely old active
mutations leave all triangle data fixed, which gives the lift.
\end{proof}

To enforce the hypothesis of Proposition~\ref{prop:freeze}, use
the gcd of each labelled row, taken to be zero if the row is
zero. Mutation at its own index negates the row. At any other
index \(k\), the mutation negates its entry in column \(k\)
and changes each remaining entry by an integer multiple of
that entry. Thus the old gcd divides the new gcd, and the inverse
mutation gives equality. It follows that any successful endpoint
permutation must match row gcds.

For the endpoints of the preceding section let \(K_*\) be the
largest absolute entry in their common active principal block.
Each active row contains a nonzero principal entry, and therefore
its gcd is positive and at most \(K_*\). For each frozen index
\(f\) choose a distinct odd prime \(p_f>K_*\). Multiply the frozen
row and column at \(f\) by \(2p_f\), leaving the active scales
equal to one. This positive diagonal scaling commutes with each
active mutation: both terms of the correction at \((i,j)\)
receive the same factor, the product of the scales at \(i,j\).
It is injective, and the frozen indices are required to be fixed
in the intermediate equivalence, so it preserves equivalence in
both directions. The scaled row at \(f\) has gcd exactly \(4p_f\)
since the old entries were even and a four-vertex component
supplies an incidence of magnitude \(2\) before scaling.

Apply Proposition~\ref{prop:freeze} with \(G_f=4p_f^2\). The old
active gcds are still at most \(K_*\); the gcd at \(f\) is \(4p_f\)
and at each of its six triangle vertices it is \(4p_f^2\).
The three types are distinct, and the choice of primes makes the
old frozen indices individually identifiable. The converse lift
fixes the triangles pointwise. Consequently ordinary
equivalence of the enlarged matrices is exactly the intermediate
equivalence already constructed.

\section{Fixed-source undecidability}

\begin{proof}[Proof of Theorem~\ref{thm:undecidable}]
Given a word \(u\) in the generators of the fixed group \(G_0\),
construct the two endpoints above with \(w=[x,u]\). The reduction
is effective: the fixed parameters may be built into the
algorithm, and the four variable rows are computed by
multiplication of the fixed generator matrices. The source is
fixed. If \(m\) is the number of reflection normals in
Section~\ref{sec:frame}, there are \(4m\) vertices in the main
component, \(2m+4\) frozen indices, four new active vertices for
each unordered pair of frozen indices, and six new vertices for
each formerly frozen index. Thus the final order is
\[
 4m+4\binom{2m+4}{2}+7(2m+4)=8m^2+46m+52.
\]
The two matrices are equivalent exactly when \(u=1\) in \(G_0\)
by \eqref{eq:frame}, Proposition~\ref{prop:core}, the correction
of the frozen--frozen block, and Proposition~\ref{prop:freeze}.
This proves recursively enumerable hardness for the fixed
source. To semidecide equivalence, enumerate all finite
mutation words and the finitely many final permutations, computing
the matrix entries exactly and accepting on equality.
\end{proof}
\section{Exact cover and strong NP-hardness}\label{sec:strong-np}

\begin{proof}[Proof of Theorem~\ref{thm:strong-np}]
We reduce from Exact Cover by 3-Sets, which is NP-complete \cite[SP2]{gj}.
The instance consists of a set \(E\) of size \(3K\) and a list of
\(m_0\) three-element subsets of \(E\). The question is whether \(K\)
members of the list partition \(E\). Send the empty universe to
two zero matrices of order two. If some element appears in no
triple, use the zero matrix and the matrix for a single edge of
weight two on two vertices. In order two mutations and relabeling
preserve the absolute value of the off-diagonal entry. For the
remaining instances \(K\ge1\). Extend the original list by empty
sets to obtain \(E_1,\ldots,E_m\), where \(m=\max\{m_0,2K+1,7\}\).
Write \(\mathbf 1_{\mathcal P}\) for the indicator of a condition
\(\mathcal P\), equal to one if it holds and zero otherwise. Set
\[
a=4(K+3),\qquad M=a+1,\qquad G=2M^2.
\]

\subsection{The two matrices}

The matrix \(B\) has control vertices \(u_1,\ldots,u_m\), two
vertices \(p,q\), and data vertices \(r_e\) for \(e\in E\) and \(r_0\)
(the latter has a label distinct from all \(r_e\)). Its entries are
specified by
\[
\begin{aligned}
 b_{u_i p}&=-a,& b_{u_i q}&=a,& b_{pq}&=-a^2K,\\
 b_{r_e u_i}&=-2M\mathbf 1_{e\in E_i},&
 b_{r_e p}&=0,& b_{r_e q}&=2aM,\\
 b_{r_0u_i}&=-2M,& b_{r_0p}&=0,& b_{r_0q}&=2aKM .
\end{aligned}
\]
The reverse entries follow by skew symmetry, and all remaining
entries are zero. To replace \(p\) by four copies, replace it with
mutually nonadjacent vertices \(p_1,\ldots,p_4\) and give each of them
half of each incidence of \(p\). Call the clones and \(q\) the
five outputs. Write \(X_0\) for the result applied
to \(B\), and \(Y_0\) for the result applied after exchanging \(p\)
and \(q\) in \(B\).

In each of \(X_0,Y_0\), attach to each data vertex two separate
directed three-cycles of edge weight \(G\). Join the data vertex to
just one vertex of each cycle, with entry \(G\) in the row of the
data vertex for the first cycle and \(-G\) for the second. There
are no other edges incident to the new vertices. Call the resulting
matrices \(X=(x_{ij})\) and \(Y=(y_{ij})\). Their order and maximum
entry magnitude satisfy
\[
 N=m+21K+12,\qquad
 \max_{i,j}\{|x_{ij}|,|y_{ij}|\}
 \leq \max\{a^2K/2,2aKM,G\}.
\]
All entries are even. These bounds give polynomial output size in
either encoding.

The row gcd is invariant under mutation as shown in
Section~\ref{sec:unfreeze}. At both endpoints the
row greatest common divisors are
\[
\begin{array}{c|ccccc}
\text{vertices}&u_i&p_j&q&r_e,\ r_0&\text{new cycle vertices}\\ \hline
\text{row greatest common divisor}&2&a/2&a&2M&G.
\end{array}
\]
In a control row, the clone and neutral-row incidences give
\(\gcd(a/2,2M)=2\), since \(a/2\) is even and \(2M=4(a/2)+2\).
All entries are even, giving the exact gcd. Each data row has an entry of
magnitude \(2M\), and the displayed formulas show all its entries
are multiples of \(2M\). For the other classes a control incidence
or an internal cycle incidence attains the indicated value, which
divides all entries in the row. The five values are distinct.
Thus the final permutation of any successful word preserves these
five vertex classes.

\subsection{Eliminating data mutations}

Use Proposition~\ref{prop:freeze} with the data vertices as the
frozen indices and weight \(G\) at each attachment. The five
row gcds verify its permutation hypothesis. Every successful
word from \(X\) to \(Y\) therefore gives a word from \(X_0\) to a
class-preserving permutation of \(Y_0\) using only controls and
outputs. Conversely a word on controls and outputs taking
\(X_0\) exactly to \(Y_0\) lifts with all attached triangles fixed.

\subsection{Growth away from the control and output cubes}

We use a multipartite version of the growth argument for forks
\cite[Section~2]{warkentin}. We apply it to words on the
principal vertices, meaning the controls and the five outputs.
The weight of an arrow is its positive matrix entry.
Partition the vertices into classes having no edges within them, with all pairs in different classes
adjacent by edges of weight at least two. One class is partitioned
into \(D\) and \(U\), where \(D\ne\varnothing\). The other
classes form two nonempty ordered lists, denoted
\(O_1,\ldots,O_s\) and \(I_1,\ldots,I_t\).
Outside \(D\), arrows point forward in the block order
\[
 O_1,\ldots,O_s,U,I_1,\ldots,I_t ,
\]
omitting \(U\) when empty. The arrows incident with \(D\) point
from \(D\) to each \(O_j\) and from each \(I_j\) to \(D\).
Require that for every \(d\in D\), \(o\in\bigcup_jO_j\), and
\(i\in\bigcup_j I_j\), the weight of \(o\to i\) exceed
both weights of \(d\to o\) and \(i\to d\).

A mutation outside \(D\) weakly increases all absolute entries,
strictly increases their sum over unordered vertex pairs, and
preserves the described form. If the mutated vertex belongs to
\(U\), its only directed two-step paths go from an outgoing class
to an incoming class. Mutation increases each such weight by the product of
the two incident weights. This product exceeds each factor,
and the mutated vertex moves from \(U\) to \(D\).
If the mutated vertex \(k\) lies in \(O_j\), its incoming
vertices lie in \(D,O_1,\ldots,O_{j-1}\); its outgoing vertices
lie in \(O_{j+1},\ldots,O_s,U,I_1,\ldots,I_t\).
These two lists become the new ordered lists on the two sides,
the new return set is \(\{k\}\), and the new unused part of its
class is \(O_j\setminus\{k\}\).
Along each directed two-step path through \(k\), the endpoint edge
increases by the product if it is missing or points forward.
The product is at least twice the larger of the incident
weights, so the new cross inequality is strict. An opposite edge occurs only on a path \(d\to k\to i\) with
\(d\in D\), \(i\in\bigcup_j I_j\). If the path weights are
\(x,y\) and the opposite edge has weight \(z\), then \(y>x,z\)
and \(x\geq2\). The new forward weight satisfies
\(xy-z>(x-1)y\ge y>\max\{x,z\}\). These inequalities give the new cross inequalities
and strict growth, as there is at least one such path. Edges
from the old \(D\) to the old \(U\) are created if \(U\) was
nonempty. The case \(k\in I_j\) follows by reversing all arrows
and both block orders, which commutes with mutation.

Start at a matrix of this form and take a mutation in an
\(O_j\) or \(I_j\) class. Until the path returns to its starting
matrix, it can be represented by a nonempty word of the growth
moves just described, with the first commuting block a subset
of that same class. Maintain a list of blocks, each a nonempty subset of one ordered
class at the state before the block. Its first mutation starts a
new return set, and the other mutations add members of that class
to it. The last block therefore equals the current return set.
A mutation at an unused vertex extends the last block, and one in
an ordered class starts a new block. If the next letter belongs
to the return set, commute its occurrence in the last block
to the end and cancel the two equal letters. All members of the
block are mutually nonadjacent throughout it. A surviving subset
can be replayed in any order: its first move starts a return set,
and the others are unused vertices. If the block empties, its
starting state and the preceding block are recovered. The first
block stays in the initial class until it empties, at which point
the principal matrix has returned to the starting matrix.
Each cancellation and commutation is an identity on the entire
matrix, including the data rows. In particular the excursion
up to its first return acts as the identity on these rows.

A subset \(S\subseteq\{1,\ldots,m\}\) of control mutations
commutes at \(X_0\). On its principal matrix the controls stay
independent. For \(i\in S\) the entries from \(u_i\) to
each clone and to \(q\) are \(a/2,-a\), respectively; for
\(i\notin S\) they are \(-a/2,a\). The clone-to-\(q\)
entry is \(-a^2(K-|S|)/2\), since each selected control adds
\((a/2)a=a^2/2\) through the path from a clone to \(q\).
The principal states indexed by these subsets form the first
control cube, in which mutating a control toggles its membership
in the subset.
The second has the signs reversed at corresponding principal
matrices, beginning at \(Y_0\). Mutating all the controls in
a specified subset means mutating each once.

If \(|S|\ne K\), the principal matrix has the growth form
above. When \(|S|<K\), take \(D=\{u_i:i\notin S\}\),
\(U=\{u_i:i\in S\}\), the \(O\)-class \(\{q\}\)
and the \(I\)-class of four clones. When \(|S|>K\), swap
the two groups of controls and interchange the output classes.
The cross weight \(a^2|K-|S||/2>a\) gives the strict
inequalities. Mutation at any output begins an excursion.
For \(S\) proper and nonempty the first move creates every
edge between the controls in \(S\) and its complement. The
independent classes then all have size less than \(m\),
and the growth representative preserves that bound since
no absolute entry decreases. A control-cube state has an
independent set of size \(m\).

If \(S\) is empty or full, put \(d=|K-|S||\).
A single clone mutation gives total arrow weight
\(ma^3d/4+ma+2a^2d\). Indeed, the output edges contribute
\(2a^2d\), the clone incidences with the controls contribute
\(2ma\), and each path through the selected clone contributes \(a^3d/4\)
against the old \(q\)-control edge of weight \(a\).
Mutating \(q\) first instead contributes \(a^3d/2\) against each
old clone-control edge of weight \(a/2\), giving
\(4m(a^3d/2-a/2)+ma+2a^2d\), which is larger.
The maximum total weight in either control cube is at most
\(3am+2a^2(m-1)\). Subtracting this bound from the first
expression gives at least
\(m(a^3/4-2a-2a^2)+4a^2>0\).
Thus in these cases too, an excursion must return to its
starting matrix before reaching a control cube.

If \(|S|=K\), all five outputs are nonadjacent and form a
commuting cube. Mutating \(r\) of the four clones, with \(0\leq r\leq4\),
and mutating \(q\) exactly when \(e=1\), with \(e\in\{0,1\}\),
creates a common cross-control weight
\(|r-4e|a^2/4\). In the first control cube each mutated clone
adds \(a^2/4\) to the entry from a selected to an unselected
control, and mutating \(q\) subtracts \(a^2\). All output
incidences with controls reverse precisely at the mutated
outputs. The two ends \((r,e)=(0,0),(4,1)\) belong to
opposite control cubes. At an intermediate state, the two
control groups are the \(O\)- and \(I\)-classes, ordered in
the direction of the cross-control arrows. The return set
consists of the outputs pointing towards the \(O\)-class,
and the other outputs form \(U\). When \(r-4e>0\), the
return set consists of the mutated clones and unmutated \(q\).
When \(r-4e<0\), it consists of the unmutated clones and mutated
\(q\). Both control classes are nonempty since \(0<K<m\);
the return set is nonempty and cross dominance holds
because \(a^2/4>a\). A control move begins a growth
excursion with independent classes of size at most
\(\max\{K,m-K,5\}<m\). It cannot reach a control cube before
returning to the intermediate state. Reversing arrows gives
all these assertions for the second control cube.

Track a successful word from its initial control cube. At a
control-cube state, stay in that cube for a control mutation or
enter its attached output cube at \(|S|=K\) for an output mutation.
In an output cube track the subset of outputs mutated so far.
The endpoint has \(m\) independent controls, so it cannot occur
in the interior of an output cube. Each move outside the tracked
cubes begins an excursion that must return to its entrance parent
before the endpoint. Erase it using the block argument. This gives
a word in control cubes and output cubes. Within a cube, commuting
and canceling letters replaces any segment by the symmetric
difference of its two endpoint subsets, on the full matrix. An
output segment returning to its entrance corner thus erases,
and a segment crossing to the opposite control cube uses all
five outputs exactly once. Wrap each such traversal by the same
control subset \(S\) on both sides, so it runs between the two
control bases. Between traversals the inserted subsets cancel
against the actual control movements by symmetric difference.
A single residual control subset remains at the end.
With an even number of traversals, matching the
target incidences would require this subset to be all controls,
but its clone-to-\(q\) weight would be \(a^2(m-K)/2\), which
differs from the required \(a^2K/2\). With an odd number the
residual subset must be empty. Thus any successful word has
a representative made of an odd number of wrapped traversals.

\subsection{The exact cover condition}

Use the four-copy construction on the full matrix \(B\).
A mutation at an index other than \(p\) commutes with this
construction: corrections involving a copy have one factor
halved, and paths between copies through the mutated vertex
have opposite signs and contribute zero. For mutation at \(p\),
the four copies are mutually nonadjacent, so their mutations
commute. Their corrections to any pair outside the copies add
up to the original correction at \(p\), since each contributes
one quarter. They reverse all half-incidences. Thus a wrapped
traversal can be computed on the full matrix before copying.

Let \(\sigma\) exchange the labels \(p,q\) before copying.
At a control subset \(S\) of size \(K\), the outputs are
nonadjacent. Mutating them both is an involution and their two
mutations commute. Conjugation by \(\sigma\) exchanges their
order and fixes every control mutation. The wrapped word is
the conjugate of these two output mutations by the control
word. Composing it with \(\sigma\) gives an involution returning
to the first principal base. After any number of traversals the
normalized matrix is the unexpanded endpoint with \(\sigma\)
applied if and only if the number is odd. This follows from
equivariance and the commutation with \(\sigma\) at the two
bases.

Write \(b_{ij}\) for the entries at the current normalized base.
For any data vertex \(r\), put
\[
\begin{aligned}
 U_i&=-b_{ru_i}, & T&=b_{rp}+b_{rq},\\
 \ell_R&=T-a\sum_{i\in R}U_i
 & &\bigl(R\subseteq\{1,\ldots,m\},\ |R|=K\bigr).
\end{aligned}
\]
After the first control subset \(S\) in the wrapped traversal,
the two output entries of this row are
\[
 P=b_{rp}-a\sum_{i\in S}[U_i]_+,\qquad
 Q=b_{rq}+a\sum_{i\in S}[-U_i]_+ .
\]
Here \(P+Q=\ell_S\). For selected controls the output-to-control
entries are \(-a,a\) from \(p,q\), respectively, so their combined
correction in row \(r\) is \(a([Q]_+-[-P]_+)\).
For unselected controls it is \(a([P]_+-[-Q]_+)\).
Set \(g=[P]_+-[-Q]_+\), so the first correction is \(a(\ell_S-g)\)
and the second is \(ag\). Undoing the control
subset therefore gives
\[
 U_i'=U_i+a\ell_S\mathbf 1_{i\in S}-ag .
\]
The output entries after this undoing and exchange are
\(-Q+a\sum_{i\in S}[U_i']_+\) and
\(-P-a\sum_{i\in S}[-U_i']_+\).
Their sum is \(-\ell_S+a\sum_{i\in S}U_i'\). Therefore
\[
 \ell_R'=-\ell_S+a\sum_{i\in S}U_i'-a\sum_{i\in R}U_i'.
\]
The terms in \(g\) cancel because \(|S|=|R|\). Substituting
\(a\sum_{i\in S}U_i=T-\ell_S\) and
\(a\sum_{i\in R}U_i=T-\ell_R\) gives
\[
 \ell_R'=\ell_R+\bigl(a^2(K-|R\cap S|)-2\bigr)\ell_S .
\]
In particular \(\ell_S'=-\ell_S\). This calculation applies
for every sign of every row entry.

For each \(e\in E\), the initial values of
\(\ell_R/(2aM)\) on row \(r_e\) are
\(1-\sum_{i\in R}\mathbf 1_{e\in E_i}\), all in
\([-K,K]\). The row \(r_0\) has every defect zero.
The normalized values remain integral under the displayed
action. For \(R\ne S\), the coefficient of \(\ell_S\) in the
correction to \(\ell_R\) is at least \(a^2-2>2K\).
If a vector of normalized defects starts in \([-K,K]\)
and its coordinate at \(S\) is nonzero, the move at \(S\)
makes every other coordinate have that coordinate's old sign
and magnitude at least \(a^2-2-K>K\). Coordinate \(S\)
now has the opposite sign and smaller magnitude.
At the next distinct letter, its coordinate has the common
sign, with magnitude larger than the exceptional magnitude.
After the move it becomes the exceptional coordinate, and
all other coordinates have the common sign and magnitude
larger than the new exceptional magnitude. To see this,
multiply all coordinates by their common sign off the exceptional
index. If the old exceptional coordinate is \(-t\) and the new
letter has value \(x>t\), then the old exceptional coordinate
becomes at least \(-t+(a^2-2)x>x\).
Every other unchanged-sign coordinate gains at least
\((a^2-2)x\). Thus any reduced word after its first active letter
remains outside the box.

Canceling equal consecutive normalized traversals preserves
the endpoint and odd parity. If there is no exact cover,
the first remaining letter \(S\) has a nonzero defect on
at least one constraint row. Indeed, a joint zero requires
every element to occur exactly once in the chosen \(K\)
sets, which also excludes empty padded sets. The reduced
word sends that row outside the box. At a permitted endpoint,
exchanging the output labels back to the first principal base
gives the original data up to permutations of controls and
data rows. Such permutations keep all normalized defects in
\([-K,K]\). This proves the NO direction.

If there is an exact cover \(S\), after its control mutations
the columns of \(p\) and \(q\) are opposite on every other
old vertex, since \(P+Q=0\) on all data rows and the
principal incidences are opposite. The outputs are nonadjacent,
so mutating both cancels their corrections to every other entry and exchanges their labels.
The control mutations commute with that exchange, so undoing
the control subset gives \(\sigma B\). After copying \(p\) this
is \(Y_0\), and the attached triangles are unchanged.
Thus mutating the controls of \(S\), the four copies and \(q\),
and then the controls of \(S\) in reverse order takes \(X\) to \(Y\). Its length
is \(2K+5\). Together with the order and magnitude bounds
this proves the theorem.
\end{proof}

\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup

\end{document}